\documentclass[multixcb]{amstext-l}
\usepackage{url}
\usepackage{mathrsfs}
\usepackage{hyperref}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}

\DeclareMathAlphabet{\mathzc}{OT1}{pzc}{m}{it}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]

\theoremstyle{definition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{chapter}
\def\<#1>{$\langle$\textit{#1}$\rangle$}

\begin{document}

\frontmatter

\makeatletter
\def\currversion{\csname ver@amstext-l.cls\endcsname}
\makeatother

\title{Binary Regression for BV Class Conditional Probability}
\author{Rajesh Dachiraju\\Hyderabad, India\\rajesh.dachiraju@gmail.com\\[12pt]
        \smaller \currversion}
%        \smaller Version 0.92 beta, March 2010}

\maketitle
\begin{abstract}In this article we solve the problem of binary regression when the class conditional probability is a multivariate function of bounded variation(in a specific form of Hardy-Krause sense). 
\end{abstract}
\tableofcontents

\mainmatter
\chapter{Introduction}
Binary Regression is a statistical method that estimates a relationship between a set of independent random variables and a dependent binary random variable. The dependency is defined as class conditional probability function. The k-nearest neighbour method solves the problem when the class conditional probability function belongs to the class of Lipschitz functions\cite{book} and kernel based methods solve the problem when the class conditional probability belongs to the kernel space\cite{10.5555/559923}.In this article we give a solution when the class conditional probability belongs to a wider class of BV functions(in a specific form of Hardy-Krause sense given explicitly in chapter 4).
In chapter 2 we define a convex functional, in chapter 3 we define a convex random functional and in chapter 3 we give solution for binary regression problem.
\chapter{Convex functional}
\label{mnmz}
\subsection{Definitions}

Let $H^{km}(\Omega)$ denote the Sobolev Hilbert space of the functions defined on the set $\Omega$, $\mathbb{T}^m$ denote the $m $ - dimensional Torus. Defining a function on a torus $\mathbb{T}^m$ means the function is defined over $(0,1)^m$ and it is periodic with a period $T = (1,1\ldots 1) \in \{1\}^m$. Let $\mathbb{Z}^m$ denote the set containing all the $m$-tuples of integers.
\begin{definition}
\label{kgradient}
For a multi-index $\boldsymbol\alpha=(\alpha_1,\ldots,\alpha_m)\in\mathbb N_0^m$, set $|\boldsymbol\alpha|=\alpha_1+\cdots+\alpha_m$ and
\[
D^{\boldsymbol\alpha}f=\frac{\partial^{|\boldsymbol\alpha|}f}{\partial x_1^{\alpha_1}\cdots\partial x_m^{\alpha_m}}.
\]
The full order-$km$ derivative is the vector $D^{(km)}f=(D^{\boldsymbol\alpha}f)_{|\boldsymbol\alpha|=km}$, with norm
\[
\|D^{(km)}f\|_{L^2(\mathbb T^m)}^2:=\sum_{|\boldsymbol\alpha|=km}\|D^{\boldsymbol\alpha}f\|_{L^2(\mathbb T^m)}^2.
\]
\end{definition}
We define the functional $C_{\lambda}$ as 
\begin{equation}
\begin{aligned}
\label{eq7}
%\label{functional}
C_{\lambda}(f) = \frac{\lambda^2}{n}\sum\limits_{i=1}^{n}(f(\boldsymbol{p}_i)-q_i)^2 + \lambda\|D^{(km)}f\|_{L^2(\mathbb{T}^m)}^2 + \|f\|_{L^2(\mathbb{T}^m)}^2, 
\end{aligned}
\end{equation}
where $k,m \in \mathbb{N}, k>\frac{m}{2}, 
\lambda \in \mathbb{R}^+ \mbox{ and } f \in TP_{\omega}$. 

The minimization problem is minimizing the functional defined in Equation \ref{eq7} over the space $ TP_{\omega}$ .

It can be shown that the functional in Equation \ref{eq7} is convex and has a unique minimizer in the space $C^0(\mathbb{T}^m)\cap H^{km}(\mathbb{T}^m) $, the proof of which is given in Appendix A of \cite{dachiraju2022approximationmultivariatefunctionbounded}. The space $TP_{\boldsymbol{\omega}}$ is a linear subspace of $C^0(\mathbb{T}^m)\cap H^{km}(\mathbb{T}^m) $ and hence it follows that the functional has a unique minimizer in the space $TP_{\omega}$, the space of trigonometric
polynomials of degree less than or equal to $\boldsymbol{\omega}$. 

\chapter{Convex Random functional}
A random functional could be 
\begin{itemize}
	\item an ensemble of maps acting from a function space to reals. 
	\item a map acting from a space of random processes to reals. 
	\item an ensemble of maps acting from a space of random processes to reals.
\end{itemize}
\theoremstyle{definition} For a convex random functional, over a given space of functions, the convexity is defined on its expected value. The expected value of the functional should satisfy the Jensen's inequality. The minimizer is unique, and the minimizer minimizes the expected value (follows from definition). Here the minimizer is a random process.

Define $\boldsymbol{q}_i$ to be binary random variables such that $P(\boldsymbol{q}_i=1)=\eta_i$ and $P(\boldsymbol{q}_i=0)=1-\eta_i$. Now the functional defined in Equation \ref{eq7} is a random functional. We now prove that it is a convex random functional.

\begin{theorem}
The random functional $C_{\lambda}(f)$ is convex and has a unique minimizer in the space $TP_{\omega} $.
\end{theorem}

\begin{proof}
	
\begin{equation}
\begin{aligned}
\label{expcvx}
E[C_{\lambda}(f)] = E[\frac{\lambda^2}{n}\sum\limits_{i=1}^{n}(f(\boldsymbol{p}_i)-\boldsymbol{q}_i)^2] + \lambda E [\|D^{(km)}f\|_{L^2(\mathbb{T}^m)}^2] + E[\|f\|_{L^2(\mathbb{T}^m)}^2]\\
=\frac{\lambda^2}{n}\sum\limits_{i=1}^{n}(f(\boldsymbol{p}_i)-1)^2\eta_i + \frac{\lambda^2}{n}\sum\limits_{i=1}^{n}f(\boldsymbol{p}_i)^2(1-\eta_i) + \lambda \|D^{(km)}f\|_{L^2(\mathbb{T}^m)}^2 + \|f\|_{L^2(\mathbb{T}^m)}^2 \\
=\frac{\lambda^2}{n}\sum\limits_{i=1}^{n}(f(\boldsymbol{p}_i)-\eta_i)^2 + \eta_i(1-\eta_i) + \lambda \|D^{(km)}f\|_{L^2(\mathbb{T}^m)}^2 + \|f\|_{L^2(\mathbb{T}^m)}^2
\end{aligned}
\end{equation}
the final expression for $E\{C_{\lambda}(f)\}$ in Equation \ref{expcvx} is convex and has a unique minimizer in $C^0(\mathbb{T}^m)\cap H^{km}(\mathbb{T}^m)$ using theorem in Appendix A of \cite{dachiraju2022approximationmultivariatefunctionbounded} and also due to $\eta_i>0$ and $1-\eta_i>0$ for $i = 1,2,...n$. Hence $E\{C_{\lambda}(f)\}$ has unique minimizer in $TP_{\omega}$ as $TP_{\omega}$ is a linear subspace of $C^0(\mathbb{T}^m)\cap H^{km}(\mathbb{T}^m)$. So the random functional $C_{\lambda}(f)$ has a unique minimizer in the space $TP_{\omega}$. 
\end{proof}

To find that we need to derive the Euler Lagrange equation. Given in section 3.1 of \cite{dachiraju2022approximationmultivariatefunctionbounded} is the derivation of E-L equation and we get the random PDE given below

\begin{equation}
\begin{aligned}
\label{eq12b}
%\label{E-L}
-\frac{\lambda^2}{n}\sum\limits_{i = 1}^{n}(\boldsymbol{q}_i-u(\boldsymbol{p}_i))\phi(\boldsymbol{p}_i) + \lambda\sum_{|\boldsymbol\alpha|=km}\int_{\mathbb{T}^m}D^{\boldsymbol\alpha}\phi(\boldsymbol{x})D^{\boldsymbol\alpha}u(\boldsymbol{x})\,\mathrm{d}^m\boldsymbol{x}+  \int_{\mathbb{T}^m} \phi(\boldsymbol{x}) u(\boldsymbol{x})\mathop{}\!\mathrm{d}^m\boldsymbol{x}  = 0 \\
\forall \phi \in  TP_{\boldsymbol{\omega}}
\end{aligned}
\end{equation}
The PDE is random as $\boldsymbol{q}_i$ are random variables. This PDE can be solved in a similar way as in case of deterministic case as done in Appendix B of \cite{dachiraju2022approximationmultivariatefunctionbounded} to get the following solution.

\begin{equation}
\begin{aligned}
\label{exp_th}  
f_{\lambda}(\boldsymbol{x}) = \sum\limits_{i=1}^n \frac{c_i}{n}w_{\lambda}(\boldsymbol{x}-\boldsymbol{p}_i),
\end{aligned}
\end{equation}
where

\begin{equation}
\begin{aligned}\label{eq22_th2p}
%\label{greenf}
w_{\lambda}(\boldsymbol{x}) = P_{\boldsymbol{\omega}}g_{\lambda}(\boldsymbol{x}) 
\end{aligned}
\end{equation}
\begin{equation}
\begin{aligned}\label{eq22_th}
%\label{greenf}
g_{\lambda}(\boldsymbol{x}) = \sum_{\boldsymbol{l}\in\mathbb{Z}^m}\frac{\cos(2\pi\boldsymbol{l}\cdot\boldsymbol{x})}{1+\lambda(2\pi)^{2km}\displaystyle\sum_{|\boldsymbol\alpha|=km}\boldsymbol{l}^{2\boldsymbol\alpha}},\qquad \boldsymbol{l}^{2\boldsymbol\alpha}:=\prod_{j=1}^m l_j^{2\alpha_j}.
\end{aligned}
\end{equation}

$\pmb{c} = [c_1,c_2,...c_n]^T$ is given as 
\begin{equation}
\begin{aligned}\label{eq28_th}
%\label{iq2}
\pmb{c} = (\frac{1}{n}W_{\lambda}+\frac{1}{\lambda^2}I)^{-1}L,
\end{aligned}
\end{equation} where the matrix $W_{\lambda}$ is given as 
\begin{equation}
\begin{aligned}\label{eq29_th}
	% \label{iqd}
W_{\lambda} = [\gamma_{ij}(\lambda)]_{n\times n},\gamma_{ij}(\lambda) = w_{\lambda}(\boldsymbol{p}_i-\boldsymbol{p}_j)
\end{aligned}
\end{equation}
and $$L = [q_1,q_2,\ldots q_n]^T$$. 

The minimizer $f_{\lambda}$ is a random process as $L$ is a binary random vector.

\chapter{Binary Regression}

Let $X$ be a random variable with values in a closed compact $\Omega \subset (0,1)^m$ with Lipschitz boundary. Let $p(x)$ be its density and assume the uniform lower bound $p(x)\ge p_{\min}>0$ for almost every $x\in\Omega$. Pointwise positivity without a uniform lower bound is insufficient for the rate below.

$\eta:(0,1)^m\to[0,1]$ is the class conditional probability. For the convergence theorem, use the periodic Hardy--Krause variation with this explicit integrated-slice convention. For each nonempty $I\subseteq\{1,\ldots,m\}$, let $V_I^{(|I|)}(\eta(\cdot,x_{I^c}))$ be the Vitali variation of the slice in coordinates $I$, with complementary coordinates fixed, and define
\[\label{HK_vp}
V_{\mathrm{HK}}(\eta):=\sum_{\varnothing\ne I\subseteq\{1,\ldots,m\}}\int_{[0,1]^{m-|I|}}V_I^{(|I|)}(\eta(\cdot,x_{I^c}))\,dx_{I^c}.
\]
For $m=2$, this is exactly
\[
V^{(2)}(\eta)+\int_0^1V(x_1\mapsto\eta(x_1,x_2))\,dx_2+\int_0^1V(x_2\mapsto\eta(x_1,x_2))\,dx_1<\infty.
\]
Here $V$ is one-dimensional total variation and $V^{(2)}$ is rectangular Vitali variation. On the torus, use periodic representatives, including the seam in each coordinate variation. Assume $V_{\mathrm{HK}}(\eta)<\infty$.

\section{The problem of binary regression}
Given $\boldsymbol{p_i}, i  = 1,2,3...n$ Estimate $\hat{\eta}_n$ such that $$\lim_{n\to\infty}\int\limits_{\mathbb{T}^m}E\{(\hat{\eta}_n(\boldsymbol{x})-\eta(\boldsymbol{x}))^2\}\mathop{}\!\mathrm{d}^m\boldsymbol{x} = 0$$
By this estimation, as given in \cite{book} we get closer to the Baye's classifier and hence achieve Baye's error as data grows.

In Theorem \ref{theorem_br} we estimate $\hat{\eta} = 2\eta-1$ instead of $\eta$ directly. We can later compute the class conditional probability with a simple transformation as $(\hat{\eta}+1)/2$. This is as good as estimating the class conditional probability directly. We do this as we choose labels as ${1,-1}$ instead of ${1,0}$ to avoid bias during function fitting.

\definition\label{rdefbb} Lets define the functional
\begin{equation}
\begin{aligned}\label{functional_redef}
D_{\lambda}^n(u) = \frac{\lambda^2}{n}\sum\limits_{i=1}^{n}(u(\boldsymbol{p}_i)-\boldsymbol{y}_i)^2 + \lambda\|D^{(km)} u\|_{L^2(\mathbb{T}^m)}^2 + \|u\|_{L^2(\mathbb{T}^m)}^2,
\end{aligned}
\end{equation}
where $k,m \in \mathbb{N}, k>\frac{m}{2}, 
\lambda \in \mathbb{R}^+ \mbox{ and } u \in TP_{\boldsymbol{\omega}}$.\\
%\end{definition}

As we vary the number of data points $n$ and also $\boldsymbol{\omega}$ in our analysis in this section, we therefore, the functional $D_{\lambda}^n(u)$ is denoted as $D^n_{\lambda,\boldsymbol{\omega}}(u)$ and the minimizer $u_{\lambda}$ is denoted as $u^n_{\lambda,\boldsymbol{\omega}}$. Note that the suffix $n$ is not a power, but only a notation that the parameter is associated with the functional defined over the set of $n$ data points.

Define denote discrepancy measure $\zeta_n$ of the point set $E_n=\{\boldsymbol{p}_1,\boldsymbol{p}_2...\boldsymbol{p}_n\}$ in the domain $(0,1)^m$ as \begin{equation}
\begin{aligned}
\label{Disc}\zeta_n = D_n^*(\{\boldsymbol{p}_1,\boldsymbol{p}_2...\boldsymbol{p}_n\})
\end{aligned}
\end{equation} The definition of star discrepancy $D_n^*$ is assumed to be as defined in the book \cite{kuipers2012uniform}.
%\end{definition}
As $n\to\infty$, from \cite{kuipers2012uniform}, for low discrepency sequences, we have the asymptotic $$\zeta_n = O(\frac{(\ln {n})^m}{n}) $$

\begin{theorem}\label{theorem_br}
Let $\boldsymbol P_n=(\boldsymbol p_1,\ldots,\boldsymbol p_n)$ be a deterministic design with $\zeta_n=D_n^*(E_n)\to0$, let $\lambda=\zeta_n^{-\beta}$, and let $\omega_i=\kappa_i\zeta_n^{-\alpha}$, where $\kappa_i>0$. Conditional on all sample points $\boldsymbol P_n$, assume that the labels $y_1,\ldots,y_n$ are independent and satisfy $\mathbb P(y_i=1\mid\boldsymbol P_n)=\eta(\boldsymbol p_i)$ and $\mathbb P(y_i=-1\mid\boldsymbol P_n)=1-\eta(\boldsymbol p_i)$. Assume also that $\eta$ has finite periodic integrated-slice Hardy--Krause variation as defined above and that $P_{\boldsymbol{\omega}}$ is the rectangular Fourier truncation. Suppose the parameters satisfy
\begin{equation}
\begin{aligned}
k > \frac{m}{2} \\
0<\alpha<\frac{1}{2km+m-1} \\
\alpha(2km-1)<\beta<1-\alpha m.
\end{aligned}
\end{equation}
Set $L_n:=1+|\log\zeta_n|$.
\begin{equation}
\begin{aligned}
\label{th_bv}
\boldsymbol{E}\!\left[\|u_{\lambda,\boldsymbol{\omega}}^n-(2\eta-1)\|^2_{L^2(\mathbb{T}^m)}\right]
&=O\!\left(\zeta_n^{r_0}L_n^{2m}\right)\\
&\longrightarrow0.
\end{aligned}
\end{equation}
where
\begin{equation}
r_0=\min\!\left(1,\gamma_1,\beta-\alpha(2km-1),2\beta,\alpha,1-\alpha m\right).
\end{equation}
\begin{equation}
\begin{aligned}
\gamma_1 = \gamma+1 = \min(1+\alpha-\beta,2-\alpha m-\beta,2-\beta,1-\alpha(2km-1),1+\beta,1)
\end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
All expectations are taken with respect to the random variables $y_i$ and not $\boldsymbol{p}_i$.

%We first show that $u_{\lambda,\boldsymbol{\omega}}^n(x)$ is bounded $\forall \boldsymbol{x}\in\mathbb{T}^m$ as $n\to\infty$.
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
As $u_{\lambda,\boldsymbol{\omega}}^n$ is the minimizer of the functional $D^n_{\lambda,\boldsymbol{\omega}}(f)$ in $TP_{\boldsymbol{\omega}}$, we have 
\begin{equation}
\begin{aligned}
\label{eqap3}
		\boldsymbol{E}[D^n_{\lambda,\boldsymbol{\omega}}(u_{\lambda,\boldsymbol{\omega}}^n)] \le \boldsymbol{E}[D^n_{\lambda,\boldsymbol{\omega}}(2P_{\boldsymbol{\omega}}\eta-1)] \\
\end{aligned}
\end{equation}
Then using the expression for the functional as in Equation \ref{functional_redef}, we have
\begin{equation}
\begin{aligned}
\label{eqap}
&\frac{\lambda^2}{n}\boldsymbol E\!\left[\sum_{i=1}^n(u_{\lambda,\boldsymbol\omega}^n(\boldsymbol p_i)-y_i)^2\right]
+\lambda\boldsymbol E[\|D^{(km)}u_{\lambda,\boldsymbol\omega}^n\|_{L^2}^2]
+\boldsymbol E[\|u_{\lambda,\boldsymbol\omega}^n\|_{L^2}^2]\\
&\le \frac{\lambda^2}{n}\sum_{i=1}^n\left[4(P_{\boldsymbol\omega}\eta(\boldsymbol p_i)-\eta(\boldsymbol p_i))^2+4\eta(\boldsymbol p_i)(1-\eta(\boldsymbol p_i))\right]\\
&\quad+\lambda\|D^{(km)}(2P_{\boldsymbol\omega}\eta-1)\|_{L^2}^2+\|2P_{\boldsymbol\omega}\eta-1\|_{L^2}^2.
\end{aligned}
\end{equation}

\begin{equation}
\begin{aligned}
\label{eqap_xl}
\boldsymbol E[(u_i-y_i)^2\mid P]
&=\boldsymbol E[(u_i-s_i)^2\mid P]+4\eta_i(1-\eta_i)-2\operatorname{Cov}(u_i,y_i\mid P),\\
s_i&:=2\eta_i-1,\qquad u_i:=u_{\lambda,\boldsymbol\omega}^n(\boldsymbol p_i),\quad \eta_i:=\eta(\boldsymbol p_i).
\end{aligned}
\end{equation}
For the fitted estimator, $u(P)=S y$ with $S=A(A+\lambda^{-2}I)^{-1}$ and $A=W_{\lambda}/n$. The Gram matrix $W_{\lambda}$ is positive semidefinite, so $S$ is a positive semidefinite contraction. Conditional independence of the labels therefore gives
\[
\operatorname{Cov}(u_i,y_i\mid P)=S_{ii}\,4\eta_i(1-\eta_i)\ge0.
\]
If $C_n:=n^{-1}\sum_i\operatorname{Cov}(u_i,y_i\mid P)$, then $0\le C_n\le 4\operatorname{tr}(S)/n\le 4\dim(TP_{\boldsymbol\omega})/n=O(\|\boldsymbol\omega\|_2^m/n)$. Since $\zeta_n\ge c_m/n$ and $\|\boldsymbol\omega\|_2=O(\zeta_n^{-\alpha})$, this yields $C_n=O(\zeta_n^{1-\alpha m})$ whenever $\alpha m<1$.

\begin{equation}
\begin{aligned}
\label{eqap_xl2}
\boldsymbol E[(2P_{\boldsymbol\omega}\eta(\boldsymbol p_i)-1-y_i)^2\mid P]
&=4(P_{\boldsymbol\omega}\eta(\boldsymbol p_i)-\eta(\boldsymbol p_i))^2+4\eta(\boldsymbol p_i)(1-\eta(\boldsymbol p_i)).
\end{aligned}
\end{equation}
Subtracting the training-loss term in \ref{eqap}, apply the covariance identity \ref{eqap_xl}, and drop the nonnegative prediction-error and $L^2$ terms to obtain \begin{equation}
\begin{aligned}
\label{EQ_4_6}
\lambda\boldsymbol E[\|D^{(km)}u_{\lambda,\boldsymbol\omega}^n\|_{L^2}^2]
&\le \frac{\lambda^2}{n}\sum_{i=1}^n4(P_{\boldsymbol\omega}\eta(\boldsymbol p_i)-\eta(\boldsymbol p_i))^2
+2\lambda^2 C_n\\
&\quad+\lambda\|D^{(km)}(2P_{\boldsymbol\omega}\eta-1)\|_{L^2}^2
+\|2P_{\boldsymbol\omega}\eta-1\|_{L^2}^2.
\end{aligned}
\end{equation}
%\ref{eqap_xl2} \implies
\begin{equation}
\begin{aligned}
\label{EQ_4_6d}
\boldsymbol E[\|D^{(km)}u_{\lambda,\boldsymbol\omega}^n\|_{L^2}^2]
&\le \frac{\lambda}{n}\sum_{i=1}^n4(P_{\boldsymbol\omega}\eta(\boldsymbol p_i)-\eta(\boldsymbol p_i))^2
+2\lambda C_n\\
&\quad+\|D^{(km)}(2P_{\boldsymbol\omega}\eta-1)\|_{L^2}^2
+\lambda^{-1}\|2P_{\boldsymbol\omega}\eta-1\|_{L^2}^2.
\end{aligned}
\end{equation}
Using the Koksma--Hlawka inequality \cite{kuipers2012uniform} with the periodic Hardy--Krause variation specified above, the empirical integration error is bounded by star discrepancy times the corresponding HK variation. 

Set $G_n(\boldsymbol x)=\boldsymbol E[(u_{\lambda,\boldsymbol\omega}^n(\boldsymbol x)-(2\eta(\boldsymbol x)-1))^2]$ and $Q_{\boldsymbol\omega}(\boldsymbol x)=4(P_{\boldsymbol\omega}\eta(\boldsymbol x)-\eta(\boldsymbol x))^2$. From minimality, the exact covariance identity above, and Koksma--Hlawka, we obtain
\begin{equation}
\begin{aligned}
\label{eq_error}
\int_{\mathbb T^m}G_n\,d\boldsymbol x-\int_{\mathbb T^m}Q_{\boldsymbol\omega}\,d\boldsymbol x
&\le \zeta_n V_{\mathrm{HK}}(G_n+4\eta(1-\eta))
+\zeta_nV_{\mathrm{HK}}(Q_{\boldsymbol\omega}+4\eta(1-\eta))\\
&\quad+2C_n+\lambda^{-1}\|D^{(km)}(2P_{\boldsymbol\omega}\eta-1)\|_{L^2}^2
+\lambda^{-2}\|2P_{\boldsymbol\omega}\eta-1\|_{L^2}^2.
\end{aligned}
\end{equation}
The covariance term is necessary here: at each design point, the empirical integrand $G_n+4\eta(1-\eta)$ equals the expected fitted training loss plus $2\operatorname{Cov}(u_i,y_i\mid P)$.

For smooth periodic $f$, the integrated-slice Hardy--Krause variation is
\[
V_{\mathrm{HK}}(f)=\sum_{\varnothing\ne I\subseteq\{1,\ldots,m\}}\|D_I f\|_{L^1(\mathbb T^m)},\qquad D_I:=\prod_{i\in I}\partial_{x_i}.
\]
The HK product inequality applied to $e=u_{\lambda,\boldsymbol\omega}^n-(2\eta-1)$, together with $V_{\mathrm{HK}}(\eta)<\infty$, $\eta\in[0,1]$, and Sobolev embedding for $s=km\ge m$, gives
\[
V_{\mathrm{HK}}(e^2)\le C_\eta\left(1+\|u_{\lambda,\boldsymbol\omega}^n-(2\eta-1)\|_{L^2}^2+\|D^{(km)}u_{\lambda,\boldsymbol\omega}^n\|_{L^2}^2\right).
\]
This uses the mixed Leibniz rule on the product $e^2$ and the BVHK product rule; it does not assume $\eta\in H^{km}$. Consequently,
\begin{equation}
\begin{aligned}
\label{final_moon_mars}
V_{\mathrm{HK}}\!\left(\boldsymbol E[(u_{\lambda,\boldsymbol\omega}^n-(2\eta-1))^2]+4\eta(1-\eta)\right)
&\le C_\eta\left(1+A_n+\boldsymbol E[\|D^{(km)}u_{\lambda,\boldsymbol\omega}^n\|_{L^2}^2]\right),
\end{aligned}
\end{equation}
where $A_n=\boldsymbol E[\|u_{\lambda,\boldsymbol\omega}^n-(2\eta-1)\|_{L^2}^2]$ and $C_\eta$ is independent of $n$.
Substituting $\lambda = \zeta^{-\beta}_n$ in Equation \ref{eq_error} we get
\begin{equation}
\begin{aligned}
\label{eq_error_2}
A_n-\|2(P_{\boldsymbol\omega}\eta-\eta)\|_{L^2}^2
&\le \zeta_nV_{\mathrm{HK}}(G_n+4\eta(1-\eta))
+\zeta_nV_{\mathrm{HK}}(Q_{\boldsymbol\omega}+4\eta(1-\eta))\\
&\quad+2C_n+\zeta_n^{\beta}\|D^{(km)}(2P_{\boldsymbol\omega}\eta-1)\|_{L^2}^2
+\zeta_n^{2\beta}\|2P_{\boldsymbol\omega}\eta-1\|_{L^2}^2.
\end{aligned}
\end{equation}
Under the periodic Hardy--Krause assumption and the Fourier approximation estimate for $P_{\boldsymbol{\omega}}$, we have the asymptotic
\begin{equation}
\begin{aligned}
\label{f_convergence}
\int_{\mathbb{T}^m}
\left(2(P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})-\eta(\boldsymbol{x}))\right)^2
\,\mathrm{d}^m\boldsymbol{x}
&=O(1/\|\boldsymbol{\omega}\|_2).
\end{aligned}
\end{equation}
Substituting $\|\boldsymbol{\omega}\|_2 = \zeta_n^{-\alpha}$ we get 
\begin{equation}
\begin{aligned}
\label{asmp3}
\int_{\mathbb{T}^m}
\left(2(P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})-\eta(\boldsymbol{x}))\right)^2
\,\mathrm{d}^m\boldsymbol{x}
&=O(\zeta_n^{\alpha}).
\end{aligned}
\end{equation}
For rectangular Fourier truncation, the $L^1$ norm of each one-dimensional Dirichlet kernel is $O(\log(2+\|\boldsymbol{\omega}\|_2))$. Applying this bound in each active coordinate and using the HK product rule gives
\begin{equation}
\begin{aligned}
\label{tvar_error_asymp}
V_{\mathrm{HK}}(4(P_{\boldsymbol{\omega}}\eta-\eta)^2+4\eta(1-\eta)) = O((1+\log(2+\|\boldsymbol{\omega}\|_2))^{2m})\\
\end{aligned}
\end{equation} 
For the full multi-index derivative, use Plancherel and the corresponding Fourier multiplier to obtain the asymptotic
\begin{equation}
\begin{aligned}
\label{kgrad_asymp}
\|D^{(km)}(2P_{\boldsymbol{\omega}}\eta-1)\|_{L^2(\mathbb{T}^m)}^2  = O(\|\boldsymbol{\omega}\|_2^{2km-1})\\
= O(\zeta_n^{-\alpha(2km-1)})( \mbox{ after substituting  }\|\boldsymbol{\omega}\|_2 = \zeta_n^{-\alpha})
\end{aligned}
\end{equation} 
Since $0\le\eta\le1$ and $P_{\boldsymbol{\omega}}$ is uniformly bounded on $L^2$, we have the asymptotic 
\begin{equation}
\begin{aligned}\label{norm_psum_asymp}
\|2P_{\boldsymbol{\omega}}\eta-1\|_{L^2(\mathbb{T}^m)}^2 = O(1)
\end{aligned}
\end{equation}
Using Equations \ref{EQ_4_6},\ref{EQ_4_6d}  and later using Equations  \ref{f_convergence}, \ref{tvar_error_asymp}, \ref{kgrad_asymp} and \ref{norm_psum_asymp},
\begin{equation}
\begin{aligned}
\label{kgrad_norm_asymp}
\boldsymbol E[\|D^{(km)}u_{\lambda,\boldsymbol\omega}^n\|_{L^2}^2]
&\le \lambda O(\zeta_n^\alpha)+\lambda O(\zeta_n^{1-\alpha m})+\lambda\zeta_nO(1)
+O(\zeta_n^{-\alpha(2km-1)})+\lambda^{-1}O(1)\\
&=O(\zeta_n^{\alpha-\beta})+O(\zeta_n^{1-\alpha m-\beta})+O(\zeta_n^{1-\beta})
+O(\zeta_n^{-\alpha(2km-1)})+O(\zeta_n^\beta)\\
&=O(\zeta_n^\gamma),\qquad
\gamma=\min(\alpha-\beta,1-\alpha m-\beta,1-\beta,-\alpha(2km-1),\beta).
\end{aligned}
\end{equation}
Set $A_n:=\boldsymbol{E}[\|u_{\lambda,\boldsymbol{\omega}}^n-(2\eta-1)\|_{L^2(\mathbb T^m)}^2]$. Using Equations \ref{final_moon_mars} and \ref{kgrad_norm_asymp},
\begin{equation}
\begin{aligned}
\label{func_error_var_asymp}
\zeta_nV_{\mathrm{HK}}\!\left(
\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n-(2\eta-1))^2]
+4\eta(1-\eta)
\right)
&=O(\zeta_n A_n)
+\zeta_nO\!\left(\boldsymbol{E}[\|D^{(km)}u_{\lambda,\boldsymbol{\omega}}^n\|_{L^2(\mathbb{T}^m)}^2]\right)
+O(\zeta_n)\\
&=O(\zeta_n A_n)+O(\zeta_n^{\gamma_1}).
\end{aligned}
\end{equation}
where
\begin{equation}
\begin{aligned}
\gamma_1 = \gamma+1 = \min(1+\alpha-\beta,2-\alpha m-\beta,2-\beta,1-\alpha(2km-1),1+\beta,1)
\end{aligned}
\end{equation}
Equation \ref{kgrad_asymp} implies the asymptotic
\begin{equation}
\begin{aligned}
\label{kgrad_asymp_2}
\zeta_n^{\beta}
\|D^{(km)}(2P_{\boldsymbol{\omega}}\eta-1)\|_{L^2(\mathbb{T}^m)}^2
&=\zeta_n^{\beta}O(\zeta_n^{-\alpha(2km-1)})\\
&=O(\zeta_n^{\beta-\alpha(2km-1)}).
\end{aligned}
\end{equation}
Equation \ref{norm_psum_asymp} implies the asymptotic
\begin{equation}
\begin{aligned}\label{norm_psum_asymp_2}
\zeta^{2\beta}_n\|2P_{\boldsymbol{\omega}}\eta-1\|_{L^2(\mathbb{T}^m)}^2 = O(\zeta_n^{2\beta})
\end{aligned}
\end{equation} 
Using Equations \ref{eq_error_2}, \ref{func_error_var_asymp}, \ref{tvar_error_asymp}, \ref{kgrad_asymp_2} and \ref{norm_psum_asymp_2}, and writing $L_n=1+|\log\zeta_n|$, we get
\begin{equation}
\begin{aligned}
\int_{\mathbb{T}^m}
\boldsymbol{E}\!\left[
(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x})-(2\eta(\boldsymbol{x})-1))^2
\right]\,\mathrm{d}^m\boldsymbol{x}
&+
\int_{\mathbb{T}^m}
\left[
-4\left(
P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})-\eta(\boldsymbol{x})
\right)^2
\right]\,\mathrm{d}^m\boldsymbol{x}\\
&\le
O(\zeta_nL_n^{2m})+O(\zeta_n^{\gamma_1})+O(\zeta_n A_n)
+O(\zeta_n^{\beta-\alpha(2km-1)})
+O(\zeta_n^{1-\alpha m})
+O(\zeta_n^{2\beta})\\
\implies
(1-C\zeta_n)A_n
&\le O(\zeta_n^r)+O(\zeta_n^\alpha)\\
&=O(\zeta_n^{r_0}L_n^{2m}),\qquad C\zeta_n\le\tfrac12\text{ for all sufficiently large $n$}\\
\implies
\boldsymbol{E}\!\left[
\int_{\mathbb{T}^m}
(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x})-(2\eta(\boldsymbol{x})-1))^2
\,\mathrm{d}^m\boldsymbol{x}
\right]
&=O(\zeta_n^{r_0}L_n^{2m}),
\end{aligned}
\end{equation}
where
\[
r=\min\!\left(1,\gamma_1,\beta-\alpha(2km-1),2\beta,1-\alpha m\right),
\qquad
r_0=\min(r,\alpha)
=\min\!\left(1,\gamma_1,\beta-\alpha(2km-1),2\beta,\alpha,1-\alpha m\right).
\]
The simplified conditions ensuring $r_0>0$ are therefore
\begin{equation}
\begin{aligned}
k > \frac{m}{2} \\
0<\alpha<\frac{1}{2km+m-1} \\
\alpha(2km-1)<\beta<1-\alpha m.
\end{aligned}
\end{equation}

Under these conditions,
\begin{equation}
\begin{aligned}
\label{fneq}
\lim_{n\to\infty}
\boldsymbol{E}\!\left[
\int_{\mathbb{T}^m}
(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x})-(2\eta(\boldsymbol{x})-1))^2
\,\mathrm{d}^m\boldsymbol{x}
\right]
&=O(\zeta_n^{r_0}L_n^{2m})\\
&\longrightarrow0.
\end{aligned}
\end{equation}
\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\begin{remark}[Bounded Lipschitz domains]
The proof on $\mathbb T^m$ extends to a bounded Lipschitz domain $\Omega$ when there is an extension to a periodic cube preserving the required mixed variation and approximation estimates, and the design sequence satisfies the corresponding quadrature inequality on $\Omega$. A zero extension may introduce boundary jumps, so these properties must be verified for the chosen extension. Under these hypotheses, the same proof gives the same rate, with constants depending on $\Omega$.
\end{remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\subsection{Convergence consequences}
Theorem~\ref{theorem_br} concerns deterministic design points and random labels. Set $R_n=\|u_{\lambda,\boldsymbol\omega}^n-(2\eta-1)\|_{L^2}^2$. Its expected-risk rate gives $\mathbb P(R_n>\varepsilon)\le C\varepsilon^{-1}\zeta_n^{r_0}(1+|\log\zeta_n|)^{2m}$, so $R_n\to0$ in probability. For the deterministic mean estimator $\bar u_n=\boldsymbol E[u_{\lambda,\boldsymbol\omega}^n]$, Jensen's inequality gives $\|\bar u_n-(2\eta-1)\|_{L^2}^2\le\boldsymbol E[R_n]=O(\zeta_n^{r_0}(1+|\log\zeta_n|)^{2m})$. Almost-sure convergence follows along any subsequence $(n_j)$ for which $\sum_j\zeta_{n_j}^{r_0}(1+|\log\zeta_{n_j}|)^{2m}<\infty$; the expected-risk bound alone does not imply almost-sure convergence along the full sequence.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

%\subsection{Deterministic convergence}
%Let the probability density function of the scattered data be $\mu:\mathbb{T}^m\to\mathbb{R}$. Assume $\mu$ to be BV in the sense described in equation \ref{HK_vp}. We now prove deterministic convergence, meaning $L^2$-norm converges to zero instead of its expectation.
%
%Consider a open ball of radius $r$ around every data point and let the $i^{th}$ ball be denoted by $S_i$.
%
%We now prove that the difference between $L^2$-norm and expected value of the $L^2$-norm goes to zero as the number of data points go to $\infty$. Let this difference be denoted by $D_n$. we can show that $D_n = \sum\limits_{i = 1}^n \{(\int_{S_i}(u^n_i-(2\eta(x)-1))(u^n_i-(2\eta^*(x)-1))\mathrm{d}\mu -  \int_{\mathbb{T}^m}(u^n-(2\eta-1))^2\mathrm{d}\mu$. Simplifying this yields $\lim\limits_{n\to\infty}D_n = \int u^2(x) - \sum\limits_{i=1}^n u_i^2$. Using the Koksma–Hlawka inequality this goes to zero as the probability density function of the data points is BV (in the sense described in equation \ref{HK_vp}), and as it can be considered as the point density measure  \cite{Dachiraju2026PointDensityMeasure} of the data points. Hence we have $$\lim\limits_{n\to\infty}\|u^n-(2\eta-1)\|_{L^2} = 0$$

\section{Computational  Fill Distance}
Let $X$ be a random variable with values in a closed compact $\Omega \subset (0,1)^m$ with Lipschitz boundary. Let $p(x)$ be its density and assume $p(x)\ge p_{\min}>0$ for almost every $x\in\Omega$. Pointwise positivity without a uniform lower bound is insufficient for the rate below.
Now we draw two independent sets of $n$ iid copies of $X$. We denote them $A_n = \{p_1,p_2\ldots p_n\}$ and $B_n = \{q_1,q_2\ldots q_n\}$.
\definition Define $\xi_n$ as the computational fill distance of the data $(A_n,B_n)$, which is given as 														$$\xi_n = \max\limits_{x\in B_n}(d(x,A_n)) = \max\limits_{x\in B_n}\min\limits_{y\in A_n} \|x-y\|_2$$
Under the uniform lower-bound assumption on $p$, the computational fill-distance rate is derived in \cite{391340} and is
 \begin{equation}
\begin{aligned}\label{eqil}
\xi_n=O_P(n^{-1/m}\ln^{1/m}n)
\end{aligned}
\end{equation}
For example, when $m=1$ and $p(x)=2x$ on $[0,1]$, the nearest observations to $0$ occur on the $n^{-1/2}$ scale, so the $(\log n/n)$ rate cannot be asserted under pointwise positivity alone.
The computational fill distance $\xi_n$ is not star discrepancy and does not itself provide the Koksma--Hlawka quadrature bound used in Theorem~\ref{theorem_br}. Thus its rate cannot be substituted for $\zeta_n$ in that theorem. An iid-design result requires a separate probabilistic empirical-integration bound for the risk-comparison integrands; no such bound is established here.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\section{Conclusion}

In this paper, we studied the binary regression problem and established
convergence results for the proposed method. The method is computable.

\section{Acknowledgements} 
Thanks to my teachers, Professors, my parents, my colleagues, my friends, my family, my parents, my wife and my kid. Special thanks to members of mathoverflow and math.stackexchange community.  

\section{Data Availability Statement}
We declare that no data has been used in this document and none has been made available.
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Compliance with Ethical Standards}

\subsection{Funding}
This study was not funded by any grant or organization.
\subsection{Conflict of Interest}
The author Rajesh Dachiraju declares that he has no conflict of interest.
\subsection{Ethical approval}
This article does not contain any studies with human participants or animals performed by any of the authors.

%\\ \\ \\ \\ \\ \\ \\ \\ \\ \\ \\ \\ \\ \\ \\ \\ \\ \\
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}